\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\eu}{\phi_{\mathrm E}}

\newcommand{\Res}{\operatorname{res}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Eb}{\bar E}

\begin{document}

\hypersetup{pdftitle={A q-analogue of L(2,chi_{-3}) is irrational},pdfauthor={Shawn Krisman}}
\title[A $q$-analogue of $L(2,\chi_{-3})$]{The series $\sum_{m\ge1}m\,b^m/(b^{2m}+b^m+1)$ is irrational for every
integer $b\ge2$}

\author{Shawn Krisman}


\begin{abstract}
Let $b\ge2$ be an integer and $\chi=\chi_{-3}$ the nontrivial character modulo~$3$. We prove that
\[
\xi(b)=\sum_{m\ge1}\frac{m\,b^m}{b^{2m}+b^m+1}=\sum_{n\ge1}\chi(n)\frac{b^n}{(b^n-1)^2}
\]
is irrational. This is the $q$-analogue of $L(2,\chi_{-3})$ at $q=1/b$, a number whose irrationality was proved
by Calegari, Dimitrov and Tang. It is the conductor-$3$ counterpart of the recent theorem that the $q$-Catalan value
$\beta_{1/p}(2)=\sum_nn\,p^n/(p^{2n}+1)$ is irrational. The proof uses a Hankel determinant with moving poles, whose
size is controlled at three places: the real place, the primes dividing $b$, and the roots of unity, where the
cyclotomic denominators live. The new point of method is to use fewer poles than the size of the determinant,
about $\frac78K$ poles in a $K\times K$ determinant. The real decay does not change, while the gains at $b$ scale like the
square of the ratio $\lambda=M/K$ and the losses at roots of unity split into parts scaling like $\lambda^3$ and
$(2-\lambda)^3$. With as many poles as rows the final
inequality holds with a margin of $0.0044$; with $\frac78K$ poles the margin is $0.057$, in units of $K^3\log b$.
As a consequence, $\sum_n\chi_{-3}(n)/U_n(t)^2$ is irrational at $t=B+B^{-1}$ for every integer $B\ge2$, where
$U_{n+1}=tU_n-U_{n-1}$, $U_0=0$, $U_1=1$; at $t=2$ this series is $L(2,\chi_{-3})$. We conjecture that
$\sum_n\chi(n)/U_n(t)^k$ is irrational for every rational $t\ge2$ and every real character $\chi$ of the parity
$\chi(-1)=(-1)^{k+1}$, the parity in which the generating $q$-series is not quasi-modular.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\chi=\chi_{-3}$ be the nontrivial Dirichlet character modulo $3$: $\chi(n)=1,-1,0$ for $n\equiv1,2,0\pmod3$.

\begin{theorem}\label{thm:main}
For every integer $b\ge2$ the number
\[
\xi(b)=\sum_{m\ge1}\frac{m\,b^m}{b^{2m}+b^m+1}
\]
is irrational.
\end{theorem}

Put $g(y)=y/(1-y)^2=\sum_{j\ge1}jy^j$. Since $\sum_{n\ge1}\chi(n)y^n=y/(1+y+y^2)$, exchanging the order of summation
in the absolutely convergent double series $\sum_{n,j}\chi(n)\,j\,b^{-nj}$ gives three forms of the same number:
\begin{equation}\label{eq:forms}
\begin{aligned}
\xi(b)&=\sum_{n\ge1}\chi(n)\,g(b^{-n})=\sum_{n\ge1}\chi(n)\frac{b^n}{(b^n-1)^2}\\
&=\sum_{N\ge1}\frac{\sigma_\chi(N)}{b^N},\qquad \sigma_\chi(N)=\sum_{d\mid N}\chi(N/d)\,d .
\end{aligned}
\end{equation}
With $q=1/b$ the middle sum is $\sum_n\chi(n)q^n/(1-q^n)^2$, and
$(1-q)^2\sum_n\chi(n)q^n/(1-q^n)^2\to\sum_n\chi(n)/n^2=L(2,\chi_{-3})$ as $q\to1^-$ (dominated convergence, since
$(1-q)^2q^n/(1-q^n)^2\le1/n^2$). So $\xi(b)$ is a $q$-analogue of $L(2,\chi_{-3})$ at $q=1/b$, in the same way as the
$q$-zeta values $\zeta_q(k)$ of \cite{KRZ06} and the $q$-beta values of \cite{JM11} are $q$-analogues of $\zeta(k)$ and
of Dirichlet's $\beta(k)$. Calegari, Dimitrov and Tang proved that $L(2,\chi_{-3})$ is irrational; in fact $1$,
$\zeta(2)$ and $L(2,\chi_{-3})$ are linearly independent over $\QQ$ \cite{CDT}.

The $q$-series $\sum_N\sigma_\chi(N)q^N$ in \eqref{eq:forms} is an Eisenstein-type series of weight $2$ with the odd
character $\chi_{-3}$. Since $\chi_{-3}(-1)=-1\ne(-1)^2$, it is not a modular form: weight and character have
opposite parity, as for $\zeta(3)$ and for Catalan's constant $\beta(2)$.

\subsection*{A family through $L(2,\chi_{-3})$}
For real $t\ge2$ let $U_0(t)=0$, $U_1(t)=1$, $U_{n+1}(t)=tU_n(t)-U_{n-1}(t)$; so $U_n(t)\in\ZZ[t]$, $U_n(2)=n$,
$U_n(3)=F_{2n}$, and $U_n(t)\ge n$. For a Dirichlet character $\psi$ and an integer $k\ge2$ put
\[
Z_{\psi,k}(t)=\sum_{n\ge1}\frac{\psi(n)}{U_n(t)^k},\qquad Z_{\psi,k}(2)=L(k,\psi).
\]
For rational $t$ every term is rational. If $t=x+x^{-1}$ with $x>1$, then $U_n(t)=(x^n-x^{-n})/(x-x^{-1})$ and
\[
Z_{\psi,k}(t)=(x-x^{-1})^k\sum_{n\ge1}\psi(n)\frac{x^{kn}}{(x^{2n}-1)^k}.
\]
For $k=2$ the sum on the right is $\sum_n\psi(n)g(x^{-2n})$. With $\psi=\chi_{-3}$ and $x=B$ an integer, this is
$\xi(B^2)$ by \eqref{eq:forms}.

\begin{corollary}\label{cor:family}
For every integer $B\ge2$, $Z_{\chi_{-3},2}(B+B^{-1})=(B-B^{-1})^2\,\xi(B^2)$ is irrational. In particular
$\sum_{n\ge1}\chi_{-3}(n)/U_n(5/2)^2=\frac94\,\xi(4)\notin\QQ$, and $\xi(2)=1.5979265793\ldots$ is irrational.
\end{corollary}

The function $t\mapsto Z_{\chi_{-3},2}(t)$ is continuous on $[2,\infty)$, with the value $L(2,\chi_{-3})$ at $t=2$.
Corollary~\ref{cor:family} gives its irrationality on the sequence $t=B+B^{-1}$; at $t=2$ it is the theorem of
\cite{CDT}. We expect the following.

\begin{conjecture}\label{conj:family}
Let $k\ge2$ and let $\psi$ be a real Dirichlet character \textup{(}the trivial character allowed\textup{)} with
$\psi(-1)=(-1)^{k+1}$. Then $Z_{\psi,k}(t)$ is irrational for every rational $t\ge2$.
\end{conjecture}

For the trivial character and $k=3$ this is the conjecture of \cite{KriB}. What is known:
\begin{itemize}
\item At $t=2$: $Z_{1,3}(2)=\zeta(3)\notin\QQ$ \cite{Ape79} and $Z_{\chi_{-3},2}(2)=L(2,\chi_{-3})\notin\QQ$ \cite{CDT}.
The conjecture at $t=2$ contains the irrationality of $\zeta(5)$ and of Catalan's constant $Z_{\chi_{-4},2}(2)$, so it
is out of reach in general.
\item $\psi=1$, $k=3$: every integer $t\ge3$ \cite{KriL} and every $t=B+B^{-1}$ \cite{KriB}.
\item $\psi=\chi_{-4}$, $k=2$: $Z_{\chi_{-4},2}(B+B^{-1})=(B-B^{-1})^2\beta_{1/B^2}(2)$, where
$\beta_{1/p}(2)=\sum_mm\,p^m/(p^{2m}+1)$, so the points $t=B+B^{-1}$ follow from the theorem of \cite{UPLC} that
$\beta_{1/p}(2)\notin\QQ$ for every integer $p\ge2$. At $t=L_{2c}$ (Lucas numbers; e.g.\ $t=3$),
$Z_{\chi_{-4},2}(L_{2c})=5F_{2c}^2\sum_mm/L_{4cm}$, which is irrational by \cite{TH639}. Both references are unrefereed
and AI-assisted; \cite{UPLC} has a Lean proof.
\item $\psi=\chi_{-3}$, $k=2$: the points $t=B+B^{-1}$, by Theorem~\ref{thm:main}.
\end{itemize}
In the complementary parity $\psi(-1)=(-1)^k$ the generating $q$-series is quasi-modular. For $\psi=1$ and even $k$,
and for $\psi=\chi_{-4}$ and odd $k$, transcendence at algebraic $q$ follows from Nesterenko's theorem \cite{Nes96}:
see \cite{DNNS97} (which also covers the analogous series $\sum_nF_n^{-2}$) and \cite{JM11} (the odd $q$-beta values
$\beta_q(2s+1)$). We expect the same for other $\psi$. At $t=2$ these are the $L$-values
$L(k,\psi)\in\pi^k\overline{\QQ}$. The conjecture concerns the other parity, in which the generating $q$-series is not
quasi-modular, so that Nesterenko's theorem gives nothing.

\subsection*{Related results}
For $q$-analogues of $\zeta(k)$ with $1/q\in\ZZ$ the refereed literature has dimension estimates for the space
spanned by $1$ and the odd values \cite{KRZ06,JM10}. $\zeta_q(1)$ and $\zeta_q(2)$ are irrational
\cite{Bor91,PVA07}; $\zeta_q(2)$, a quasi-modular value, is even transcendental by Nesterenko's theorem. For the $q$-analogues of Dirichlet's beta function, Jouhet and Mosaki \cite{JM11} proved that at
least one of $\beta_q(2),\beta_q(4),\dots,\beta_q(20)$ is irrational when $1/q$ is an integer other than $\pm1$.

The closest results are recent, unrefereed and AI-assisted. Theorem~\ref{thm:main} is the conductor-$3$ counterpart of
the theorem of \cite{UPLC}: $\beta_{1/p}(2)$, which is $\sum_n\chi_{-4}(n)g(p^{-n})$ in the notation
of~\eqref{eq:forms}, is irrational for every integer $p\ge2$. That work has a complete Lean formalisation and uses the
moving-pole Hankel determinant of \cite{UPL} (the case $\zeta_{1/p}(3)$). For the character $\chi_{-4}$ at Lucas-type
denominators there are also \cite{TH639}, which proves $\sum_nn/L_{2an}\notin\QQ(\sqrt5)$ for every $a\ge1$ together
with a field-exclusion theorem for $\beta_q(2)$, and \cite{TH942}, on the growth of the dimension spanned by the even
$q$-beta values at real quadratic units. Our own work \cite{Kri26,KriL,KriB} treats the trivial character in weight
$3$. We know of no earlier irrationality result for any $q$-analogue of $L(2,\chi_{-3})$. (We searched the web,
the Hexagon preprint server (hexagonmath.org), GitHub and Zenodo in December~2026, but not MathSciNet.)

Two ingredients of our proof are adapted from the $\chi_{-4}$ argument of \cite{UPLC}, and we credit them there. The
first is the use of the reciprocal symmetry $g(1/y)=g(y)$ to find $b$-adic content in the determinant by a
$b$-adic translation of the tails (Section~\ref{sec:badic}); in \cite{UPLC} this gives the content
$p^{5K^3/6+O(K^2)}$, while the exact exponent of Proposition~\ref{prop:badic} is obtained here. The second is the vanishing of full-period character sums
at roots of unity whose order is divisible by the conductor, which makes the tails periodic on clusters of poles
(Lemma~\ref{lem:period}). What is new here is the conductor-$3$ instance and its mod~$3$ cost analysis, and the use of
fewer poles than rows, described next.

\subsection*{The method}
We use a $K\times K$ Hankel determinant $\Delta_K(X)$ built from the moments of a linear functional with
$M=\lfloor\lambda K\rfloor$ moving poles, $0<\lambda\le1$, a polynomial in $X$ of degree at most $M$. If
$\xi(b)$ were rational, a suitable multiple of $\Delta_K(\xi(b))$ would be a nonzero integer of absolute value less
than $1$. Four estimates enter, each in units of $K^3\log b$:
\begin{center}
\small
\begin{tabular}{llll}
\toprule
 & general $\lambda$ & $\lambda=\frac78$ & \\
\midrule
real decay of $\Delta_K(\xi)$ & $-\frac14$ & $-0.25$ & Prop.~\ref{prop:decay}\\
$b$-adic content & $-\frac32\lambda^2$ & $-1.1484375$ & Prop.~\ref{prop:badic}\\
cyclotomic denominators & $+C(\lambda)$ & $+1.3412884$ & Sections~\ref{sec:cyclo}--\ref{sec:size}\\
nonvanishing & infinitely many $K$ & & Prop.~\ref{prop:nonvan}\\
\midrule
total & & $\le-0.0571$ & \\
\bottomrule
\end{tabular}
\end{center}
Here
\begin{equation}\label{eq:Cclosed}
C(\lambda)=\Bigl(\frac3{16}+\frac{41169}{3136\,\pi^2}\Bigr)\lambda^3+\frac9{4\pi^2}(2-\lambda)^3,
\end{equation}
and the value at $\lambda=\frac78$ is certified in Proposition~\ref{prop:size}: $C(\frac78)\le1.3412884$, against the
budget $\frac14+\frac32(\frac78)^2=1.3984375$. The proof uses only this certified upper bound. The closed form
\eqref{eq:Cclosed} is a computer-algebra evaluation, and three independent evaluations of the constant agree with it
(Remark~\ref{rem:closed}).

The decay does not depend on $M$: it comes from a basis with double zeros at the nodes $b^{-n}$, $3\nmid n$, and the
poles are far away. The content gain is proportional to $M^2K$. The cyclotomic cost has a part proportional to $M^3$
(double poles of the tails and clustered poles) and a part proportional to $(2K-M)^3$ (simple poles of the moments
at roots of unity of order divisible by $3$). With $M=K$ the cost is $C(1)=1.74560$ against the budget $1.75$: the
argument still closes, but with a margin of $0.0044$. With $\lambda=\frac78$ the margin is $0.0571$, thirteen times
larger; the optimum is $\lambda\approx0.8757$. The same device roughly doubles the measured margin for the problem of
\cite{KriB} (Remark~\ref{rem:lucasb}).

\subsection*{Organisation}
Section~\ref{sec:construction} defines the functional, its moments and the determinant. Sections~\ref{sec:decay}
and~\ref{sec:nonvan} prove the real decay and the nonvanishing, Section~\ref{sec:badic} the $b$-adic content, and
Section~\ref{sec:cyclo} the local bounds for the cyclotomic denominators. Section~\ref{sec:size} computes the constant
$C(\lambda)$ and Section~\ref{sec:proof} assembles the proof. Section~\ref{sec:remarks} contains numerical data and
remarks, and Section~\ref{sec:lean} the status of the formal verification.

\section{The construction}\label{sec:construction}

Throughout, $b\ge2$ is an integer, $q=1/b$, $w=q^3$, $\chi=\chi_{-3}$ and $g(y)=y/(1-y)^2$, so that $g(1/y)=g(y)$
and $\xi=\xi(b)=\sum_{n\ge1}\chi(n)g(q^n)$. We write $\theta=s\,\frac{d}{ds}$ and
\[
S_N=\sum_{n=1}^N\chi(n)\,g(q^n)\in\QQ .
\]
The integers $K\ge2$ (the size of the determinant) and $1\le M\le K$ (the number of poles) are parameters; from
Section~\ref{sec:size} on, $M=\lfloor\lambda K\rfloor$. Let $h_m$ be the complete homogeneous symmetric polynomial of
degree $m$ ($h_0=1$, $h_m=0$ for $m<0$).

For $h$ analytic on a neighbourhood of the disc $|s|\le q$ put
\[
L(h)=\sum_{n\ge1}\chi(n)\,(\theta h)(q^n).
\]
The series converges absolutely, since $(\theta h)(s)=O(s)$.

\begin{lemma}\label{lem:moments}
\textup{(i)} $L(s^m)=\nu_m:=m\,\dfrac{q^m-q^{2m}}{1-q^{3m}}=\dfrac{m\,q^m}{1+q^m+q^{2m}}$ for $m\ge0$; in particular
$\nu_0=0$.
\textup{(ii)} For $a\ge1$, $L\bigl(1/(1-w^as)\bigr)=\xi-S_{3a}$.
\end{lemma}
\begin{proof}
(i) $\theta s^m=ms^m$, and $\sum_n\chi(n)y^n=(y-y^2)/(1-y^3)$. (ii) $\theta(1-cs)^{-1}=cs/(1-cs)^2=g(cs)$, so the left
side is $\sum_{n\ge1}\chi(n)g(q^{n+3a})=\sum_{N>3a}\chi(N)g(q^N)$, because $\chi(N-3a)=\chi(N)$.
\end{proof}

Let $D_M(s)=\prod_{a=1}^M(1-w^as)$; its zeros $r_a=w^{-a}=b^{3a}$ lie outside the disc $|s|\le q$. For a polynomial
$P$ write
\[
\frac{P}{D_M}=Q_P+\sum_{a=1}^M\frac{\Res_a(P)}{1-w^as},\qquad \Res_a(P)=\frac{P(r_a)}{\prod_{c\ne a}(1-w^{c-a})},
\]
with a polynomial $Q_P$. Let $X$ be an indeterminate and $L_X$ the linear map with $L_X(s^m)=\nu_m$ and
$L_X\bigl(1/(1-w^as)\bigr)=X-S_{3a}$. Put
\[
\Delta_K(X)=\det\bigl[L_X(s^{i+j}/D_M)\bigr]_{0\le i,j<K}\in\QQ[X].
\]
By Lemma~\ref{lem:moments}, $\Delta_K(\xi)=\det[L(s^{i+j}/D_M)]$. The $(i,j)$ entry is
$L(Q_{s^{i+j}})+\sum_a\Res_a(s^{i+j})(X-S_{3a})$, and the matrix of $X$-coefficients,
$\bigl[\sum_a\Res_a(s^{i+j})\bigr]_{i,j}$, has rank at most $M$ (it is $\sum_a\beta_au_au_a^{\mathsf T}$ with
$u_a=(r_a^i)_i$ and $\beta_a=\Res_a(1)$). Hence $\deg\Delta_K\le M$.

\subsection*{The formal parameter}
Replacing $q$ by an indeterminate $\tau$ in all of the above gives rational functions of $\tau$ with rational
coefficients: $w=\tau^3$, $r_a=\tau^{-3a}$,
\[
\nu_m=\frac{m\,\tau^m}{1+\tau^m+\tau^{2m}},\qquad S_N=\sum_{n\le N}\chi(n)\frac{\tau^n}{(1-\tau^n)^2}.
\]
Let $\Delta_{K,\tau}(X)\in\QQ(\tau)[X]$ be the resulting polynomial; $\Delta_K(X)$ is its value at $\tau=1/b$.

\begin{lemma}\label{lem:ring}
The coefficients of $\Delta_{K,\tau}(X)$ lie in $\ZZ[\tau,\tau^{-1},\Phi_d(\tau)^{-1}:d\ge1]$. More precisely, the
only denominators other than powers of $\tau$ are divisors of
\begin{itemize}
\item $1-\tau^{3c}$, $1\le c\le M-1$ (differences of poles);
\item $1+\tau^m+\tau^{2m}=(1-\tau^{3m})/(1-\tau^m)$, $1\le m\le2K-2-M$ (moments);
\item $(1-\tau^n)^2$, $n\le3M$, $3\nmid n$ (tails).
\end{itemize}
\end{lemma}
\begin{proof}
The leading coefficient of $D_M$ is $\pm\tau^{3M(M+1)/2}$, a unit of $\ZZ[\tau^{\pm1}]$, so division by $D_M$
keeps $Q_{s^k}$ in $\ZZ[\tau^{\pm1}][s]$; it has degree $\le k-M\le2K-2-M$. The residues
$\Res_a(s^k)=\tau^{-3ak}/\prod_{c\ne a}(1-\tau^{3(c-a)})$ give the first item, $\nu_m$ the second (and $\nu_0=0$),
$X-S_{3a}$ with $a\le M$ the third. The determinant is a polynomial in the entries.
\end{proof}

\section{Real decay}\label{sec:decay}

The functional $L$ is a sum over the nodes $q^n$ with $3\nmid n$. List them in decreasing order:
$y_m=q^{e(m)}$, $m\ge1$, with $e(m)=\lceil3m/2\rceil-1$ (the exponents $1,2,4,5,7,8,\dots$). Put
\[
B_j(s)=\prod_{u=1}^j\bigl(s-y_{\lceil u/2\rceil}\bigr),\qquad a_j=\sum_{u=1}^je\bigl(\lceil u/2\rceil\bigr),
\]
so $B_j$ is monic of degree $j$ with double roots $y_1,y_2,\dots$ (and a simple root $y_{(j+1)/2}$ if $j$ is odd), and
$\prod|\text{roots of }B_j|=q^{a_j}$.

\begin{lemma}\label{lem:aj}
$a_j\ge(3j^2-2j)/8$ for $j\ge0$, and hence $2\sum_{j<K}a_j\ge\frac18K(K-1)(2K-3)\ge\frac14K^3-K^2$.
\end{lemma}
\begin{proof}
$e(m)=(3m-1)/2$ for odd $m$ and $(3m-2)/2$ for even $m$, so $\sum_{m\le t}e(m)\ge(3t^2-t)/4$. Hence
$a_{2t}=2\sum_{m\le t}e(m)\ge(3(2t)^2-2(2t))/8$ and $a_{2t+1}=a_{2t}+e(t+1)\ge(3t^2+2t+1)/2=(3j^2-2j+3)/8$ with
$j=2t+1$. Summing, $2\sum_{j<K}a_j\ge\frac14\sum_{j<K}(3j^2-2j)=\frac18K(K-1)(2K-3)$.
\end{proof}

\begin{proposition}\label{prop:decay}
There is an absolute constant $c_0$ such that for all $b\ge2$ and $1\le M\le K$
\begin{align*}
\log|\Delta_K(\xi)|&\le-2\Bigl(\sum_{j<K}a_j\Bigr)\log b+K\log(c_0K^{3/2})\\
&\le-\Bigl(\frac{K^3}4-K^2\Bigr)\log b+O(K\log K).
\end{align*}
\end{proposition}
\begin{proof}
Put $W=1/D_M$. Since $B_i$ is monic of degree $i$, the change of basis from $(s^i)$ to $(B_i)$ is unitriangular, and
$\Delta_K(\xi)=\det[L(B_iB_jW)]_{i,j<K}$.

\emph{The weight.} On $|s|\le q$ we have $|w^as|\le q^{3a+1}\le2^{-3a-1}$, so $|W(s)|\le\prod_{a\ge1}(1-2^{-3a-1})^{-1}$
and $|\theta W(s)|=|W(s)|\,\bigl|\sum_aw^as/(1-w^as)\bigr|\le C_W|s|$, with $C_W$ absolute (independent of $b$ and
$M$).

\emph{One entry.} The value $(\theta h)(y_m)$ depends only on the $1$-jet of $h$ at $y_m$. If
$m\le\lfloor\max(i,j)/2\rfloor$, then $B_iB_j$ has a double zero at $y_m$ and the term vanishes. Let
$R=\lfloor\max(i,j)/2\rfloor+1$ and $m\ge R$. Every root $\varrho$ of $B_i$ or $B_j$ is one of
$y_1,\dots,y_{\lceil\max(i,j)/2\rceil}$, so $\varrho\ge y_R\ge y_m$ and $0\le\varrho-y_m\le\varrho$. Write
$B_iB_j=\prod_v(s-\varrho_v)$ and expand $\theta(B_iB_jW)$ by the product rule: $\theta(s-\varrho_u)=s$, so the term in
which $\theta$ falls on the factor $s-\varrho_u$ has absolute value at most
\[
y_m\prod_{v\ne u}\varrho_v\cdot|W(y_m)|\le\frac{y_m}{y_R}\,q^{a_i+a_j}C_W,
\]
and the term in which it falls on $W$ is at most $q^{a_i+a_j}C_Wy_m$, which is also bounded by the right side.
There are $i+j+1$ terms, and $\sum_{m\ge R}y_m/y_R\le\sum_{k\ge0}q^k\le2$, since $e$ is strictly increasing. Hence
\[
|L(B_iB_jW)|\le2C_W(i+j+1)\,q^{a_i+a_j}.
\]

\emph{Hadamard.} Factor $q^{a_i}$ out of row $i$ and $q^{a_j}$ out of column $j$. The remaining matrix has entries of
absolute value at most $2C_W(2K-1)$, so by Hadamard's inequality its determinant is at most
$(\sqrt K\cdot2C_W\cdot2K)^K$. This gives the first inequality with $c_0=4C_W$, and Lemma~\ref{lem:aj} the second.
\end{proof}

\begin{remark}
The bound does not depend on $M$, and it is close to the truth: for $b=2$ the measured values of
$\log|\Delta_K(\xi)|/(K^3\log2)$ are $-0.2504$, $-0.2443$, $-0.2421$, $-0.2424$, $-0.2432$ for $K=10,14,20,28,36$,
and they agree for different $M$ to four digits. [Numerical]
\end{remark}

\section{Nonvanishing}\label{sec:nonvan}

In this section the number of poles depends on the size: $M=M_K$ with
\begin{equation}\label{eq:MK}
M_K\le M_{K+1}\le M_K+1,\qquad K-M_K\to\infty,
\end{equation}
for instance $M_K=\lfloor7K/8\rfloor$. We write $\Delta_K$ for the determinant built with $M_K$ poles.

\begin{proposition}\label{prop:nonvan}
Under \eqref{eq:MK}, $\Delta_K(\xi)\ne0$ for infinitely many $K$.
\end{proposition}

The argument is the one of \cite[Section~6]{KriL} with two changes: the functional has double poles, and the
inequality $K-M_K\to\infty$ shortens the last step. Let
\[
\cF(z)=L\Bigl(\frac1{z-s}\Bigr)=\sum_{n\ge1}\chi(n)\frac{q^n}{(z-q^n)^2}\qquad(|z|>q).
\]
It extends to a meromorphic function on $\CC\setminus\{0\}$ with a pole of order exactly $2$ at every $q^n$ with
$3\nmid n$. These poles accumulate at $0$, so $\cF$ is not a rational function. At infinity
$\cF(z)=\sum_{k\ge0}\nu_kz^{-k-1}=O(z^{-2})$, since $\nu_0=0$.

\begin{proof}[Proof of Proposition~\ref{prop:nonvan}]
Write $D_K^\ast=D_{M_K}$ and $x_a=w^{-a}$ for its zeros.

\emph{Step 1.} Suppose $\Delta_K(\xi)=0$. A nonzero kernel vector gives a polynomial $Q_K\ne0$ of degree $\le K-1$ with
$L(s^iQ_K/D_K^\ast)=0$ for $0\le i<K$. For $|z|>q$ put $R_K(z)=L\bigl(Q_K(s)/((z-s)D_K^\ast(s))\bigr)$; expanding
$1/(z-s)=\sum_is^iz^{-i-1}$ gives $R_K(z)=O(z^{-K-1})$. The polynomial
$P(z,s)=\bigl(Q_K(s)D_K^\ast(z)-Q_K(z)D_K^\ast(s)\bigr)/(z-s)$ gives
\[
D_K^\ast(z)R_K(z)=Q_K(z)\cF(z)-T_K(z),\qquad T_K(z)=-L\bigl(P(z,s)/D_K^\ast(s)\bigr),
\]
where $T_K$ is a polynomial in $z$. So $E_K:=\cF Q_K-T_K=D_K^\ast R_K$ is $O(z^{M_K-K-1})$ at infinity, and
$E_K(x_a)=0$ for $a\le M_K$, because $R_K$ is analytic at $x_a$ ($|x_a|>q$).

\emph{Step 2.} Suppose $\Delta_K(\xi)=\Delta_{K+1}(\xi)=0$, and put
$V=T_{K+1}Q_K-T_KQ_{K+1}=Q_{K+1}E_K-Q_KE_{K+1}$. This is a polynomial, and at infinity
$Q_{K+1}E_K=O(z^{M_K-1})$ and $Q_KE_{K+1}=O(z^{M_{K+1}-3})=O(z^{M_K-2})$ by \eqref{eq:MK}; so $\deg V\le M_K-1$. It
vanishes at the $M_K$ distinct points $x_1,\dots,x_{M_K}$, because $M_K\le M_{K+1}$. So $V=0$, i.e.\
$T_K/Q_K=T_{K+1}/Q_{K+1}$.

\emph{Step 3.} Suppose $\Delta_K(\xi)=0$ for all $K\ge K_0$. By Step~2 all the $T_K/Q_K$ equal one reduced fraction
$T/Q$, so $Q_K=U_KQ$ and $T_K=U_KT$ with polynomials $U_K\ne0$. Then $E:=\cF Q-T$ is not zero, as $\cF$ is not
rational, and it has a Laurent expansion at infinity with some leading exponent $k_0$. From $U_KE=E_K$ we get
$\deg U_K+k_0\le M_K-K-1$, which is negative for large $K$ by \eqref{eq:MK}. This contradicts $U_K\ne0$.
\end{proof}

\begin{remark}
With $M=K$, as in \cite{KriL,KriB}, Step~3 needs a different argument, because then $E_K=O(z^{-1})$ only. Numerically,
$\Delta_K(\xi)\ne0$ in every case we computed ($K\le20$ with $M=K$, and $K\le14$ with several $M<K$).
\end{remark}

\section{The $b$-adic content}\label{sec:badic}

Put $\kappa=b^{3M(M+1)/2}=\prod_{a=1}^Mr_a$.

\begin{proposition}\label{prop:badic}
For every prime $p\mid b$, every coefficient $c$ of $\Delta_K(X)$ satisfies $v_p(c)\ge(K-1)\,v_p(\kappa)
=\frac32M(M+1)(K-1)\,v_p(b)$. In other words $\Delta_K(X)\in\kappa^{K-1}\ZZ_{(p)}[X]$.
\end{proposition}

The idea comes from the $\chi_{-4}$ case in \cite{UPLC}, where it gives the content $p^{5K^3/6+O(K^2)}$: by the symmetry $g(1/y)=g(y)$ the partial sums $S_{3a}$
are also partial sums of a $p$-adically convergent series, and after a translation of $X$ the tails become power
series in the poles $r_a$.

\begin{proof}
Work in $\QQ_p$, where $|b|_p<1$.

\emph{The matrix.} Let $F(s)=\prod_{a=1}^M(s-r_a)$. Since $1-w^as=-w^a(s-r_a)$, $D_M=(-1)^MF/\kappa$, so
$\Delta_K(X)=\bigl((-1)^M\kappa\bigr)^K\det[T_{i+j}(X)]$ with $T_k(X)=L_X(s^k/F)$. For $k\ge0$,
\[
\frac{s^k}F=\sum_{j=0}^{k-M}h_{k-M-j}(r)\,s^j+\sum_{a=1}^M\frac{r_a^k}{F'(r_a)\,(s-r_a)},\qquad r=(r_1,\dots,r_M),
\]
and $L_X\bigl(1/(s-r_a)\bigr)=-w^aL_X\bigl(1/(1-w^as)\bigr)=-(X-S_{3a})/r_a$. Hence
\begin{equation}\label{eq:Tk}
T_k=\sum_{j=0}^{k-M}h_{k-M-j}(r)\,\nu_j-\sum_{a=1}^M\frac{r_a^{k-1}}{F'(r_a)}\,(X-S_{3a}).
\end{equation}

\emph{The tails.} Since $g(q^n)=g(b^n)$, $S_{3a}=\sum_{n\le3a}\chi(n)g(b^n)$, and $g(b^n)=b^n/(1-b^n)^2\in
b^n\ZZ_{(p)}$. So $\xi_p:=\sum_{n\ge1}\chi(n)g(b^n)$ converges in $\ZZ_p$. Put $Y=X-\xi_p$. Then, with $n=N+3a$ and
$\chi(N+3a)=\chi(N)$,
\[
X-S_{3a}=Y+\sum_{n>3a}\chi(n)g(b^n)=Y+r_a\Gamma(r_a),
\]
where $\Gamma(r)=\sum_{N\ge1}\chi(N)\,b^N/(1-rb^N)^2$.
Expanding $(1-rb^N)^{-2}$ and summing over $N$ first (the double series converges absolutely in $\QQ_p$ for
$|r|_p\le1$),
\[
\Gamma(r)=\sum_{n\ge0}\gamma_nr^n,\qquad \gamma_n=(n+1)\frac{b^{n+1}-b^{2n+2}}{1-b^{3n+3}}\in b^{n+1}\ZZ_{(p)} .
\]

\emph{Two residue identities.} For $m\ge0$, $\sum_ar_a^m/F'(r_a)=h_{m-M+1}(r)$ (the coefficient of $s^{-1}$ at
infinity of $s^m/F$). The residues of $1/(sF(s))$ sum to $0$, so
$\sum_a1/(r_aF'(r_a))=-1/F(0)=-(-1)^M/\kappa$.

\emph{The entries.} Inserting $X-S_{3a}=Y+\sum_n\gamma_nr_a^{n+1}$ into \eqref{eq:Tk},
\begin{align*}
T_k&=\sum_{j}h_{k-M-j}(r)\nu_j-Y\,h_{k-M}(r)-\sum_{n\ge0}\gamma_n\,h_{k+n-M+1}(r)\qquad(k\ge1),\\
T_0&=(-1)^M\frac{Y}{\kappa}-\sum_{n\ge0}\gamma_n\,h_{n-M+1}(r).
\end{align*}
Here $\nu_j=j(b^{2j}-b^j)/(b^{3j}-1)\in\ZZ_{(p)}$, $h_m(r)\in\ZZ$, and $|h_m(r)|_p\le|b|_p^{3m}$, so the series converge
and $T_k\in\ZZ_p[Y]$ for $k\ge1$, $T_0\in\kappa^{-1}\ZZ_p[Y]$.

\emph{Conclusion.} Only the $(0,0)$ entry of $[T_{i+j}]$ is non-integral, by one factor $\kappa^{-1}$. Expanding along
the first row, $\det[T_{i+j}]\in\kappa^{-1}\ZZ_p[Y]$, so $\Delta_K\in\kappa^{K-1}\ZZ_p[Y]=\kappa^{K-1}\ZZ_p[X]$, as
$\xi_p\in\ZZ_p$. The coefficients of $\Delta_K(X)$ are rational, and $\QQ\cap\ZZ_p=\ZZ_{(p)}$.
\end{proof}

\begin{remark}\label{rem:badic}
For $M=K$ the bound is sharp: the coefficient of $X^K$ is $\pm\kappa^{K-1}$, and for $b=2$, $K\le20$ the $2$-part of
the content of $\Delta_K(X)$ is exactly $2^{\frac32(K^3-K)}$. [Numerical] In \cite{KriB} the analogous entrywise
argument recovers only five sixths of the corresponding amount, because the weight there is a half-integer power of
$w$. Here the inversion $y\mapsto1/y$ is an exact symmetry of $g$, and nothing is lost.
\end{remark}

\section{Cyclotomic denominators}\label{sec:cyclo}

By Lemma~\ref{lem:ring} the denominators of $\Delta_{K,\tau}(X)$ are products of cyclotomic polynomials and powers
of $\tau$. In this section we bound the order of the pole at each root of unity.

\subsection{Local set-up}
Fix $d\ge1$ and a primitive $d$-th root of unity $\zeta$. Let $\varpi=\tau-\zeta$, $\cO=\QQ(\zeta)[[\varpi]]$, $\cK$ its
field of fractions, and $v$ the valuation of $\cK$. We extend $v$ to $\cK[X]$ by the minimum over the coefficients
(the Gauss valuation; it is multiplicative), and write $v_\zeta(\Delta_{K,\tau})$ for the valuation of
$\Delta_{K,\tau}(X)$. Let
\[
e=\frac d{\gcd(d,3)}
\]
be the order of $w(\zeta)=\zeta^3$. Both $\tau$ and the poles $r_a=\tau^{-3a}$ are units of $\cO$.

\begin{lemma}\label{lem:local}
\textup{(a)} $v(r_a-r_c)=1$ if $e\mid a-c\ne0$, and $v(r_a-r_c)=0$ if $e\nmid a-c$.
\textup{(b)} If $3\mid d$, every $S_N$ is regular at $\zeta$. If $3\nmid d$, every $S_N$ has a pole of order at most $2$,
and $S_N$ is regular if $N<d$.
\textup{(c)} If $3\nmid d$, every $\nu_m$ is regular at $\zeta$. If $d=3e$, then $\nu_m$ is regular unless $e\mid m$ and
$3e\nmid m$, in which case it has a simple pole.
\end{lemma}
\begin{proof}
$1-\tau^N$ has a simple zero at every $N$-th root of unity. (a) $r_a-r_c=r_a(1-\tau^{3(a-c)})$, and $d\mid3(a-c)$ iff
$e\mid a-c$. (b) The term $\chi(n)\tau^n/(1-\tau^n)^2$ has a double pole at $\zeta$ iff $d\mid n$ and $3\nmid n$. If
$3\mid d$ this never happens; if $3\nmid d$ it needs $n\ge d$. (c) $\nu_m=m\tau^m(1-\tau^m)/(1-\tau^{3m})$ has a pole at
$\zeta$ iff $\zeta^m$ is a primitive cube root of unity, i.e.\ iff $\gcd(d,m)=d/3$. This needs $3\mid d$, and for
$d=3e$ it means $e\mid m$, $3e\nmid m$; the pole is simple.
\end{proof}

\emph{Clusters.} By (a), two poles $r_a$, $r_c$ ($a,c\le M$) have the same value at $\zeta$ iff $a\equiv c\pmod e$.
For $1\le\ell\le\min(e,M)$ let $I_\ell=\{1\le a\le M:a\equiv\ell\bmod e\}$, a nonempty set with smallest element $\ell$,
and $m_\ell=|I_\ell|$.

\subsection{The bound}
Put $c_A(m)=\sum_{j=0}^{m-1}\max(0,m+1-2j)$ and $c_B(m)=\sum_{j=0}^{m-1}\max(0,m-2-2j)=\lfloor(m-1)^2/4\rfloor$.

\begin{definition}\label{def:E}
\textup{(A)} If $3\nmid d$: for $1\le\ell\le\min(d,M)$ and $0\le j<m_\ell$ let $\gamma_{\ell,j}=\max(0,m_\ell+1-2j)$,
except $\gamma_{\ell,m_\ell-1}=0$ when $3\ell<d$. Put $\Eb(d)=W_A(d)=\sum_\ell\sum_j\gamma_{\ell,j}$.
\textup{(B)} If $d=3e$: put $\Eb(d)=W_B(e)+\rho_e$ with $W_B(e)=\sum_\ell c_B(m_\ell)$ and $\rho_e=\max(0,2K-M-e-1)$.
\end{definition}

The exception in (A) matters only for $m_\ell\le2$, since $\max(0,m+1-2(m-1))=\max(0,3-m)$. Without exceptions
$\sum_j\gamma_{\ell,j}=c_A(m_\ell)$. If $d\ge M$ (case A) or $e\ge M$ (case B), every cluster is a singleton. Then
$W_B(e)=0$, and $W_A(d)=2\,\#\{a\le M:3a>d\}$, that is,
\begin{equation}\label{eq:A1}
W_A(d)=2\bigl(M-\lceil d/3\rceil+1\bigr)_+\qquad(3\nmid d,\ d\ge M).
\end{equation}
In particular $\Eb(d)=0$ if $3\nmid d$ and $d>3M$, or if $d=3e$ with $e\ge\max(M,2K-M-1)$.

\begin{proposition}\label{prop:local}
For every $d\ge1$, $-v_\zeta(\Delta_{K,\tau})\le\Eb(d)$.
\end{proposition}

\subsection{An adapted basis}
For a cluster $I_\ell=\{a_1<\dots<a_m\}$ put $F_\ell=\prod_{a\in I_\ell}(s-r_a)$ and
\[
N_{\ell,j}=\frac F{F_\ell}\prod_{i=m-j+1}^m(s-r_{a_i})\qquad(0\le j<m),
\]
so $N_{\ell,j}$ vanishes at all poles of the other clusters and at the top $j$ poles of $I_\ell$. Together with
$s^iF$, $0\le i<K-M$, these are $K$ polynomials of degree $<K$; call this the \emph{adapted basis}.

\begin{lemma}\label{lem:basis}
The transition matrix from $1,s,\dots,s^{K-1}$ to the adapted basis lies in $\mathrm{GL}_K(\cO)$. Consequently
$v_\zeta(\Delta_{K,\tau})=v\bigl(\det[L_X(\varphi\psi/F)]_{\varphi,\psi}\bigr)$, the determinant over the adapted basis.
\end{lemma}
\begin{proof}
All entries of the transition matrix lie in $\cO$. The polynomials $s^iF$ are monic of degree $M+i$, so the matrix is
block triangular, and it suffices that the $N_{\ell,j}$ reduce modulo $\varpi$ to a basis of the polynomials of degree
$<M$ over $\QQ(\zeta)$. Let $\omega_\ell=\zeta^{-3\ell}$, the common value of the poles of $I_\ell$; these are distinct.
Modulo $\varpi$, $F\equiv\prod_\ell(s-\omega_\ell)^{m_\ell}$ and $N_{\ell,j}\equiv(\bar F/\bar F_\ell)(s-\omega_\ell)^j$
with $\bar F_\ell=(s-\omega_\ell)^{m_\ell}$. In $\QQ(\zeta)[s]/(\bar F)\cong\prod_\ell\QQ(\zeta)[s]/(\bar F_\ell)$ (Chinese
remainder theorem) the factor $\bar F/\bar F_\ell$ is a unit in the $\ell$-th component and zero in the others, and the
$(s-\omega_\ell)^j$, $j<m_\ell$, form a basis of the $\ell$-th component. This is the argument of
\cite[Proposition~4.2]{KriL}. The second statement follows from $D_M=(-1)^M F/\kappa$ with $\kappa$ a unit of
$\cO$.
\end{proof}

\begin{lemma}\label{lem:entries}
Let $\varphi,\psi$ be elements of the adapted basis and put $\mu_a=L_X\bigl(1/(s-r_a)\bigr)=-(X-S_{3a})/r_a$.
\textup{(i)} If $\varphi$ and $\psi$ belong to different clusters, or one of them is some $s^iF$, then $F\mid\varphi\psi$
and $L_X(\varphi\psi/F)=L(Q)$ with $Q=\varphi\psi/F\in\cO[s]$.
\textup{(ii)} If $\varphi=N_{\ell,j}$ and $\psi=N_{\ell,k}$, $I_\ell=\{a_1<\dots<a_m\}$, then
\[
\frac{\varphi\psi}F=Q+\sum_{i=1}^{m-\max(j,k)}\frac{R_{a_i}}{s-r_{a_i}},\qquad
L_X\Bigl(\frac{\varphi\psi}F\Bigr)=L(Q)+\sum_{i=1}^{m-\max(j,k)}R_{a_i}\mu_{a_i},
\]
with $Q\in\cO[s]$, $v(R_{a_i})\ge j+k-(m-1)$, and $\sum_iR_{a_i}\in\cO$.
\end{lemma}
\begin{proof}
(i) $F/F_\ell$ and $F/F_{\ell'}$ together contain every factor of $F$; and $F$ is monic in $\cO[s]$. (ii) Here
$\varphi\psi/F=P/F_\ell$ with $P=(F/F_\ell)\prod_{\text{top }j}\prod_{\text{top }k}\in\cO[s]$, and division by the monic
$F_\ell\in\cO[s]$ gives $Q\in\cO[s]$. The residue at $r_a$, $a\in I_\ell$, is $R_a=P(r_a)/F_\ell'(r_a)$; it vanishes if
$r_a$ is among the top $\max(j,k)$ poles. Otherwise $(F/F_\ell)(r_a)$ is a unit, the two top products have valuations
$j$ and $k$, and $F_\ell'(r_a)$ has valuation $m-1$, by Lemma~\ref{lem:local}(a). Finally $\sum_aR_a$ is the coefficient
of $s^{-1}$ in the expansion of $P/F_\ell$ at infinity, which lies in $\cO$ because $F_\ell$ is monic.
\end{proof}

\subsection{Case A: $3\nmid d$}
Here $e=d$, every moment is regular (Lemma~\ref{lem:local}(c)), so $L(Q)$ is regular for $Q\in\cO[s]$, and
$v(\mu_a)\ge-2$, with $v(\mu_a)\ge0$ if $3a<d$ (Lemma~\ref{lem:local}(b)).

\begin{proof}[Proof of Proposition~\ref{prop:local} in case A]
Give the basis element $N_{\ell,j}$ the weight $H_{\ell,j}=\gamma_{\ell,j}/2$ and $s^iF$ the weight $0$. We claim that
every entry $L_X(\varphi\psi/F)$ has pole order at most $H_\varphi+H_\psi$. For the entries of
Lemma~\ref{lem:entries}(i) the entry is regular. For $N_{\ell,j},N_{\ell,k}$ with $m=m_\ell$, each term $R_a\mu_a$ has
valuation $\ge j+k-(m-1)-2$, so the pole order is at most $\max(0,m+1-j-k)\le\frac12\bigl(\max(0,m+1-2j)+
\max(0,m+1-2k)\bigr)$. If $\max(j,k)=m-1$ and $3\ell<d$, the only surviving pole is $a_1=\ell$, where $\mu_\ell$ is
regular; then the entry has valuation $\ge\min(0,j+k-m+1)=0$. This covers the exceptional weights. Each term of the
Leibniz expansion of the determinant therefore has pole order at most $\sum_\varphi2H_\varphi=W_A(d)$, and
Lemma~\ref{lem:basis} gives the claim.
\end{proof}

\begin{remark}
For $d\ge M$ there is a shorter argument. No two poles coincide at $\zeta$, so in the basis $(s^i)$ the matrix is
$P+\sum_a\mu_a\beta_au_au_a^{\mathsf T}$ with $P$ and the $\beta_a$ regular. The determinant is therefore affine in
each $\mu_a$, and the pole order is at most $2\#\{a\le M:3a>d\}$.
\end{remark}

\subsection{Case B: $3\mid d$}
Here $d=3e$, all tails are regular (Lemma~\ref{lem:local}(b)), so $v(\mu_a)\ge0$, and the only poles come from the
moments $\nu_m$ with $m\in P_e:=\{m:e\mid m,\ 3e\nmid m\}$. The following lemma is the $\chi_{-3}$ form of the
full-period vanishing used in \cite{UPLC} for $\chi_{-4}$.

\begin{lemma}[periodicity]\label{lem:period}
If $3\mid d$ and $a\equiv a'\pmod e$, then $S_{3a'}-S_{3a}$ vanishes at $\zeta$. Hence $v(\mu_{a'}-\mu_a)\ge1$.
\end{lemma}
\begin{proof}
Let $a<a'$. Then $S_{3a'}-S_{3a}=\sum_{3a<n\le3a'}\chi(n)g(\tau^n)$, a sum over $(a'-a)/e$ consecutive blocks of $d=3e$
integers. At $\tau=\zeta$ each term is defined (if $\chi(n)\ne0$ then $3\nmid n$, so $\zeta^n\ne1$), and
$\chi(n)g(\zeta^n)$ depends only on $n$ modulo $d$, since $3\mid d$. The map $n\mapsto-n$ on $\ZZ/d\ZZ$ changes the sign
of $\chi(n)$ and fixes $g(\zeta^n)$, because $g(1/y)=g(y)$. So each block sums to $0$. Also $r_{a'}\equiv r_a$ modulo
$\varpi$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local} in case B]
\emph{Proper parts.} For $N_{\ell,j},N_{\ell,k}$ write, with $a_1=\min I_\ell$,
\[
\sum_iR_{a_i}\mu_{a_i}=\mu_{a_1}\sum_iR_{a_i}+\sum_iR_{a_i}(\mu_{a_i}-\mu_{a_1}).
\]
The first term is regular by Lemma~\ref{lem:entries}(ii), and the second has valuation $\ge j+k-(m-1)+1$ by
Lemma~\ref{lem:period}. So the proper part has pole order at most $\max(0,m-2-j-k)$. Give $N_{\ell,j}$ the weight
$H_{\ell,j}=\frac12\gamma''_{\ell,j}$ with $\gamma''_{\ell,j}=\max(0,m_\ell-2-2j)$, and $s^iF$ the weight $0$; then
$\sum_\varphi2H_\varphi=W_B(e)$, and as in case A the proper part of every entry has pole order at most
$H_\varphi+H_\psi$. To work with integers, multiply row $\varphi$ by $\varpi^{\lceil H_\varphi\rceil}$ and column $\psi$
by $\varpi^{\lfloor H_\psi\rfloor}$. Then $\lceil H_\varphi\rceil+\lfloor H_\psi\rfloor\ge\max(0,m-2-j-k)$ for the
pairs in one cluster (check the cases $m$ even, $m$ odd, and $\gamma''=0$), so the scaled proper parts are integral.

\emph{Polynomial parts.} Write $\nu_m=u_m\varpi^{-1}+(\text{element of }\cO)$, with $u_m\in\QQ(\zeta)$ and $u_m=0$ for
$m\notin P_e$. For $Q\in\cO[s]$ we get $L(Q)=\varpi^{-1}\sum_{m\in P_e}u_mQ_m+(\text{element of }\cO)$, where $Q_m$
is the coefficient of $s^m$. Consider the bilinear form on polynomials $f,h$ of degree $<K$ over $\cO$
\[
\mathcal B(f,h)=\sum_{m\in P_e}u_m\,[s^m]\Bigl(\frac{fh}F\Bigr)_{\!+},
\]
where $(\cdot)_+$ is the polynomial part. Every entry of the matrix over the adapted basis is
$\varpi^{-1}\mathcal B(\varphi,\psi)$ plus a term whose pole order is at most $H_\varphi+H_\psi$. The form
$\mathcal B$ has rank at most $\rho_e$ over $\cK$: if $\deg f\le e+M-K$, then $(fh/F)_+$ has degree
$\le\deg f+K-1-M<e=\min P_e$, so $\mathcal B(f,\cdot)=0$. These $f$ form a subspace of dimension $\min\bigl(K,\max(0,e+M-K+1)\bigr)$ in the
left kernel, so $\rk\mathcal B\le K-\min\bigl(K,\max(0,e+M-K+1)\bigr)\le\max(0,2K-M-e-1)=\rho_e$. The rank does not
change under the transition to the adapted basis (Lemma~\ref{lem:basis}) or under the diagonal scaling below.

\emph{The determinant.} After scaling, the matrix is $A+\varpi^{-1}B$, where $A$ has entries in $\cO[X]$ and $B$, the
scaled matrix of $\mathcal B$, has entries in $\cO$ and rank at most $\rho_e$. By multilinearity in the columns,
$\det(A+\varpi^{-1}B)=\sum_S\varpi^{-|S|}\det(A\,|_S\,B)$, the sum over sets $S$ of columns taken from $B$; a term with
$|S|>\rho_e$ vanishes, because those columns of $B$ are linearly dependent. So the scaled determinant has pole order
at most $\rho_e$, and undoing the scaling costs $\sum_\varphi(\lceil H_\varphi\rceil+\lfloor H_\varphi\rfloor)=
\sum_\varphi\gamma''_\varphi=W_B(e)$. With Lemma~\ref{lem:basis} this gives $-v_\zeta(\Delta_{K,\tau})\le W_B(e)+\rho_e$.
\end{proof}

\subsection{The global denominator}
\begin{corollary}\label{cor:global}
Let $C_K(\tau)=\prod_{d\ge1}\Phi_d(\tau)^{\Eb(d)}$, a finite product. Then $C_K(\tau)\,\Delta_{K,\tau}(X)\in
\ZZ[\tau,\tau^{-1}][X]$.
\end{corollary}
\begin{proof}
As in \cite[Corollary~5.3]{KriB}. By Lemma~\ref{lem:ring} a coefficient of $\Delta_{K,\tau}$ is
$P_1/(\tau^n\prod_d\Phi_d^{n_d})$ with $P_1\in\ZZ[\tau]$. By Proposition~\ref{prop:local}, $\Phi_d^{n_d-\Eb(d)}$
divides $P_1$ in $\QQ[\tau]$ when $n_d>\Eb(d)$, hence in $\ZZ[\tau]$ by Gauss's lemma, as $\Phi_d$ is monic.
\end{proof}

\begin{remark}\label{rem:sharp}
The local bounds are nearly sharp. With a formal parameter we computed the exact pole orders of
$\Delta_{K,\tau}$ for $2\le K\le9$, all $1\le M\le K$ and all $d$: in $1696$ cases there is no violation of
Proposition~\ref{prop:local}, and the bound is attained in $1542$. Lower bounds from $p$-adic valuations at primes
$p\,\|\,\Phi_d(b)$ ($K\le14$, ten bases) give $3556$ further cases, with the bound attained in $3139$. The bound is far
from the truth only at a few small $d$; for example at $K=M=12$ the true orders at $d=1,2,3,6$ are $23,24,12,12$
against $\Eb(d)=49,32,40,21$. These $d$ cost $O(K^2)$. [Numerical]
\end{remark}

\section{The size of the denominator}\label{sec:size}

From now on $0<\lambda\le1$ is fixed and $M=\lfloor\lambda K\rfloor$. We show that
$\sum_d\eu(d)\Eb(d)\le C(\lambda)K^3+O(K^2\log^2K)$ and compute $C(\frac78)$.

\subsection{The weights}
Let $w_A\colon(0,3]\to\RR$ and $w_B\colon(0,\infty)\to\RR$ be the continuous functions defined as follows.
\begin{itemize}
\item On each interval $[\frac1{m+1},\frac1m]$ with $m\ge3$, $w_A$ and $w_B$ are affine, with the node values
$w_A(\frac1m)=c_A(m)/m$ and $w_B(\frac1m)=c_B(m)/m$.
\item On $[\frac13,3]$:
\[
w_A(x)=\begin{cases}2,&\frac13\le x\le\frac37,\\ 3-\frac73x,&\frac37\le x\le\frac12,\\ 2-\frac x3,&\frac12\le x\le\frac34,\\
3-\frac53x,&\frac34\le x\le1,\\ 2-\frac23x,&1\le x\le3;\end{cases}
\]
$w_B$ is affine on $[\frac13,\frac12]$ from $\frac13$ to $0$, and $w_B=0$ on $[\frac12,\infty)$.
\end{itemize}
Here $c_A(m)=(m+2)^2/4$ for even $m$ and $(m+1)(m+3)/4$ for odd $m$, and $c_B(m)=\lfloor(m-1)^2/4\rfloor$. The
pieces match at $\frac13$ (where $c_A(3)/3=2$, $c_B(3)/3=\frac13$), $\frac37$, $\frac12$, $\frac34$, $1$, and
$w_A(3)=0$.

\begin{lemma}\label{lem:weights}
\textup{(i)} If $3\nmid d$ and $d\le3M$, then $|\Eb(d)-M\,w_A(d/M)|\le2$; if $3\nmid d$ and $d>3M$, then $\Eb(d)=0$.
\textup{(ii)} For every $e\ge1$, $W_B(e)=M\,w_B(e/M)$.
\end{lemma}
\begin{proof}
Let $x=d/M$ (case A) or $x=e/M$ (case B) and $k=\lfloor1/x\rfloor$, $r=M-kd$ (resp.\ $M-ke$) for $x\le1$. The
clusters $I_\ell$ with $\ell\le r$ have $k+1$ elements and the others have $k$.

\emph{No exceptions.} In case B, and in case A when $k\ge3$ (then the exception rows do not matter), the bound is
$r\,c(k+1)+(d-r)\,c(k)$ with $c=c_B$ resp.\ $c_A$ (in case B with $e$ in place of $d$, here and below). Since
$M\bigl[(1-kx)c(k+1)+((k+1)x-1)c(k)\bigr]=r\,c(k+1)+(d-r)\,c(k)$ and the left side is $M$ times the affine
interpolation of the node values, this is exactly $M\,w(x)$. For case B with $x>\frac12$ all clusters have at most two
elements and $W_B=0$; for $x\ge1$ there are no collisions.

\emph{Case A, $\frac12<x<1$.} Here $r=M-d$ clusters have two elements and $d-r$ have one. The exception concerns the
$s:=\lceil d/3\rceil-1$ classes $\ell<d/3$; it removes $1$ from a two-element cluster and $2$ from a one-element
cluster. So $\Eb(d)=4r+2(d-r)-s-\max(0,s-r)=2M-s-\max(0,s-r)$. On the other hand
$M\,w_A(x)=2M-\frac d3-\max(0,\frac d3-r)$ (the two formulas on $(\frac12,\frac34]$ and $[\frac34,1)$). Since
$t\mapsto t+\max(0,t-r)$ is $2$-Lipschitz and $|s-\frac d3|\le1$, the difference is at most $2$.

\emph{Case A, $\frac13<x\le\frac12$.} Here $k=2$: three-element clusters lose nothing, two-element clusters (those with
$\ell>r=M-2d$) lose $1$ if $\ell<d/3$. So $\Eb(d)=6r+4(d-r)-\max(0,s-r)=2M-\max(0,s-r)$, while
$M\,w_A(x)=2M-\max(0,\frac d3-r)$. The difference is at most $1$.

\emph{Case A, $x\ge1$.} By \eqref{eq:A1}, $\Eb(d)=2(M-\lceil d/3\rceil+1)_+$, against $M\,w_A(x)=2M-\frac23d$; the
difference is at most $2$, and $\Eb(d)=0$ for $d>3M$.
\end{proof}

\begin{lemma}\label{lem:wprops}
There is an absolute constant $A_1$ with $0\le w_A(x)\le A_1/x$ and $0\le w_B(x)\le A_1/x$; the total variation of $w_A$ on
$[x,3]$ and of $w_B$ on $[x,1]$ is at most $A_1/x$, for $0<x\le1$. On $[1,3]$ the functions are bounded and of bounded
variation, so the same bounds hold there after enlarging $A_1$.
\end{lemma}
\begin{proof}
$c_A(m),c_B(m)\le(m+2)^2/4$, so the node values are $O(m)=O(1/x)$. On $[\frac1{m+1},\frac1m]$ the slope of $w_A$ is
$(m+1)c_A(m)-mc_A(m+1)=O(m^2)$, so its variation there is $O(1)$; the same holds for $w_B$. Summing over $m\le1/x$
gives $O(1/x)$. On $[\frac13,3]$ the functions are piecewise affine with bounded slopes.
\end{proof}

\subsection{Mean values}
\begin{lemma}\label{lem:totient}
Let $\mathcal A(y)=\sum_{d\le y,\,3\nmid d}\eu(d)$, $\mathcal B(y)=\sum_{d\le y,\,3\mid d}\eu(d)$ and
$\tilde{\mathcal B}(z)=\sum_{e\le z}\eu(3e)$. For $y,z\ge2$,
\begin{gather*}
\mathcal A(y)=\frac9{4\pi^2}y^2+O(y\log y),\qquad\mathcal B(y)=\frac3{4\pi^2}y^2+O(y\log y),\\
\tilde{\mathcal B}(z)=\frac{27}{4\pi^2}z^2+O(z\log z).
\end{gather*}
\end{lemma}
\begin{proof}
Let $\mathcal T(y)=\sum_{d\le y}\eu(d)=\frac3{\pi^2}y^2+O(y\log y)$ \cite[Theorem~330]{HW}. Since $\eu(3e)=2\eu(e)$
for $3\nmid e$ and $3\eu(e)$ for $3\mid e$, $\mathcal B(y)=2\mathcal A(y/3)+3\mathcal B(y/3)=2\mathcal T(y/3)+
\mathcal B(y/3)$. Iterating, $\mathcal B(y)=2\sum_{i\ge1}\mathcal T(y/3^i)=\frac6{\pi^2}\cdot\frac{y^2}8+O(y\log y)$.
Then $\mathcal A=\mathcal T-\mathcal B$ and $\tilde{\mathcal B}(z)=\mathcal B(3z)$.
\end{proof}

We write $a=9/(4\pi^2)$ and $\beta=3/(4\pi^2)$ for the two densities.

\begin{lemma}[{\cite[Lemma~6.4]{KriB}}]\label{lem:partial}
Let $\alpha(n)$ be an arithmetic function with $\sum_{n\le y}\alpha(n)=\varkappa y^2+E(y)$ and $|E(y)|\le
A_0\,y\log(2+y)$ for $y\ge1$. Let $X_0>0$ and let $\mathcal F\colon(0,X_0]\to\RR$ be continuous, with
$|\mathcal F(x)|\le A_1/x$ and total variation at most $A_1/x$ on $[x,X_0]$. Then for $M\ge2$
\[
\sum_{1\le n\le X_0M}\alpha(n)\,\mathcal F(n/M)=2\varkappa M^2\int_0^{X_0}\mathcal F(x)\,x\,dx+O(M\log^2M),
\]
the implied constant depending only on $\varkappa$, $A_0$, $A_1$, $X_0$.
\end{lemma}
\begin{proof}
Riemann--Stieltjes integration by parts, as in \cite{KriB}: with $f(u)=\mathcal F(u/M)$ and $Y=X_0M$,
\[
\sum_{n\le Y}\alpha(n)f(n)=f(Y)E(Y)+\varkappa f(1)+2\varkappa\int_1^Yf(u)\,u\,du-\int_1^YE(u)\,df(u),
\]
and the last integral is $O(M\log^2M)$ by splitting $[1,Y]$ into dyadic intervals.
\end{proof}

\subsection{The constant}
Put
\begin{gather*}
I_A=\int_0^3x\,w_A(x)\,dx,\qquad I_B=\int_0^1x\,w_B(x)\,dx,\\
C(\lambda)=\lambda^3\bigl(2aI_A+18\beta I_B\bigr)+3\beta(2-\lambda)^3 .
\end{gather*}

\begin{lemma}\label{lem:const}
We have $\sum_{d\ge1}\eu(d)\Eb(d)\le C(\lambda)K^3+O(K^2\log^2K)$ and $\sum_{d\ge1}\Eb(d)=O(K^2\log K)$.
\end{lemma}
\begin{proof}
\emph{Case A.} By Lemma~\ref{lem:weights}(i), Lemma~\ref{lem:partial} with $\alpha(n)=\eu(n)[3\nmid n]$,
$\varkappa=a$, $X_0=3$, $\mathcal F=w_A$ (Lemma~\ref{lem:wprops}), and Lemma~\ref{lem:totient},
\begin{align*}
\sum_{3\nmid d}\eu(d)\Eb(d)&\le M\sum_{3\nmid d\le3M}\eu(d)w_A(d/M)+2\mathcal A(3M)\\
&=2aI_AM^3+O(M^2\log^2M).
\end{align*}
\emph{Case B, clusters.} By Lemma~\ref{lem:weights}(ii) and Lemma~\ref{lem:partial} with $\alpha(n)=\eu(3n)$,
$\varkappa=9\beta$, $X_0=1$, $\mathcal F=w_B$: $\sum_e\eu(3e)W_B(e)=18\beta I_BM^3+O(M^2\log^2M)$.

\emph{Case B, rank part.} With $L=2K-M-1$, $\sum_e\eu(3e)(L-e)_+=\int_0^L\tilde{\mathcal B}(t)\,dt=3\beta L^3+
O(L^2\log L)$.

Since $M^3=\lambda^3K^3+O(K^2)$ and $L^3=(2-\lambda)^3K^3+O(K^2)$, the three parts add up to the first claim. For the
second: by Lemmas~\ref{lem:weights} and~\ref{lem:wprops}, $\Eb(d)\le A_1M^2/d+2$ in case A and
$\Eb(3e)\le A_1M^2/e+2K$ in case B, and $\Eb(d)=0$ for $d>6K$.
\end{proof}

\begin{proposition}\label{prop:size}
\textup{(i)} $C(\frac78)\le1.3412884<\frac14+\frac32\bigl(\frac78\bigr)^2=1.3984375$.
\textup{(ii)} $\log C_K(b)\le\bigl(C(\lambda)+o(1)\bigr)K^3\log b$ as $K\to\infty$, uniformly in $b\ge2$, where
$C_K(b)=\prod_d\Phi_d(b)^{\Eb(d)}$.
\end{proposition}
\begin{proof}
(i) $C(\lambda)=\pi^{-2}\bigl[\lambda^3(\frac92I_A+\frac{27}2I_B)+\frac94(2-\lambda)^3\bigr]$, with $I_A,I_B>0$. On
$[\frac13,3]$ the integrands are explicit polynomials, and on each interval $[\frac1{m+1},\frac1m]$ the integral of
the affine function times $x$ is $\frac{z-y}6\bigl((2y+z)w(y)+(y+2z)w(z)\bigr)$ with $y=\frac1{m+1}$, $z=\frac1m$. We
computed these exactly in rational arithmetic for $3\le m\le4000$. On $(0,\frac1{4001}]$ the integrands are
nonnegative and bounded by $\frac14(1+\frac4{4001})^2$ (case A) and $\frac14$ (case B): on $[\frac1{m+1},\frac1m]$ we
have $x\le\frac1m$, and the affine function is at most the larger node value, which is $\le(m+3)^2/(4m)$, resp.\
$\le m/4$, since $c_A(m)\le(m+2)^2/4$ and $c_B(m+1)\le m^2/4$. This gives
\[
3.12285866\le I_A\le3.12292128,\qquad 0.06847645\le I_B\le0.06853894,
\]
and, with $\pi^2>9.8696044$ and the exact rational values of the partial sums, $C(\frac78)\le1.34128835$. (Script
\texttt{constant\_\allowbreak cert.py}. Two further independent evaluations, with different groupings of the
series and different tail estimates, gave the upper bounds $1.3412884$ and $1.34128832$.)

(ii) For $d\ge2$, $\Phi_d(b)=b^{\eu(d)}\prod_{c\mid d}(1-b^{-c})^{\mu(d/c)}$, so $\log\Phi_d(b)\le\eu(d)\log b+C_0$ with
$C_0=\sum_{c\ge1}|\log(1-2^{-c})|<1.25$; and $\log\Phi_1(b)<\log b$. By Lemma~\ref{lem:const},
\begin{align*}
\log C_K(b)&\le\log b\sum_d\eu(d)\Eb(d)+C_0\sum_d\Eb(d)\\
&\le C(\lambda)K^3\log b+O(K^2\log^2K\cdot\log b).\qedhere
\end{align*}
\end{proof}

\begin{remark}[Closed form]\label{rem:closed}
Summing the two series over $m$ in closed form with computer algebra gives $I_A=\frac{\pi^2}{48}+\frac{13723}{4704}$
and $I_B=\frac{\pi^2}{144}$, hence \eqref{eq:Cclosed}. Its pieces are $10/\pi^2$ from $x\ge1$ (no colliding poles),
$\frac3{32}+\frac{9809}{3136\pi^2}$ from $x<1$ in case A, $\frac3{32}$ from the clusters of case B, and
$\frac9{4\pi^2}(2-\lambda)^3$ from the rank part. The $\lambda^3$-coefficient $\frac3{16}+\frac{41169}{3136\pi^2}=
1.5176313167638\ldots$ was obtained independently by a hand derivation and by symbolic summation, which agree to
$138$ digits. The resulting value $C(\frac78)=1.34128830687\ldots$ lies in the certified enclosure
$[1.3412119,1.34128835]$ of~(i). We do not use the closed form.
Direct summation of $\sum_d\eu(d)\Eb(d)/K^3$ with $M=\lfloor7K/8\rfloor$ gives $1.341929$, $1.341608$, $1.341449$,
$1.341368$, $1.341328$, $1.341308$, $1.341298$ for $K=1000\cdot2^j$, $j=0,\dots,6$, decreasing towards
$C(\frac78)=1.341288\ldots$. [Numerical]
\end{remark}

\begin{center}
\small
\begin{tabular}{cccc}
\toprule
$\lambda$ & $C(\lambda)$ & $\frac14+\frac32\lambda^2$ & $C(\lambda)-\frac14-\frac32\lambda^2$\\
\midrule
$1$ & $1.74560$ & $1.75000$ & $-0.00440$\\
$9/10$ & $1.40978$ & $1.46500$ & $-0.05522$\\
$7/8$ & $1.34129$ & $1.39844$ & $-0.05715$\\
$5/6$ & $1.24027$ & $1.29167$ & $-0.05140$\\
\bottomrule
\end{tabular}
\end{center}
The margin $C(\lambda)-\frac14-\frac32\lambda^2$ is minimal at $\lambda\approx0.8757$, where it equals $-0.057151$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Take $\lambda=\frac78$ and $M=M_K=\lfloor7K/8\rfloor$; this sequence satisfies \eqref{eq:MK}. Suppose $\xi=u/n$ with
$u\in\ZZ$ and $n\ge1$. Let $K$ be in the infinite set of Proposition~\ref{prop:nonvan}, write
$\Delta_K(X)=\sum_{j\le M}c_jX^j$ ($c_j\in\QQ$), and put
\begin{gather*}
P_K(X)=C_K(b)\,\kappa^{-(K-1)}\,\Delta_K(X),\\
Y_K=n^M\,P_K(u/n)=\sum_{j\le M}C_K(b)\,\kappa^{-(K-1)}c_j\,u^jn^{M-j}.
\end{gather*}

\emph{$P_K$ has integer coefficients.} Fix $j$ and a prime $p$. If $p\mid b$, then $\kappa^{-(K-1)}c_j\in\ZZ_{(p)}$ by
Proposition~\ref{prop:badic}, and $C_K(b)\in\ZZ$. If $p\nmid b$: by Corollary~\ref{cor:global},
$C_K(\tau)c_j(\tau)\in\ZZ[\tau^{\pm1}]$, where $c_j(\tau)$ is the coefficient of $\Delta_{K,\tau}$, and none of the
$\Phi_d$ vanishes at $\tau=1/b$. Since $\Phi_d(1/b)=b^{-\eu(d)}\Phi_d(b)$ for $d\ge2$ ($\Phi_d$ is self-reciprocal)
and $\Phi_1(1/b)=-b^{-1}\Phi_1(b)$, we have $C_K(b)=\pm b^NC_K(1/b)$ for some $N\ge0$, so
$C_K(b)c_j\in\ZZ[1/b]\subseteq\ZZ_{(p)}$; and $\kappa$ is a power of $b$. Hence
$C_K(b)\kappa^{-(K-1)}c_j\in\ZZ_{(p)}$ for every $p$. So $Y_K\in\ZZ$.

\emph{$Y_K\ne0$}, since $Y_K=n^MC_K(b)\kappa^{-(K-1)}\Delta_K(\xi)$ and $\Delta_K(\xi)\ne0$.

\emph{$|Y_K|<1$ for large $K$.} By Propositions~\ref{prop:decay}, \ref{prop:badic} and~\ref{prop:size},
\begin{align*}
\log|Y_K|&\le M\log n+\log C_K(b)-\tfrac32M(M+1)(K-1)\log b+\log|\Delta_K(\xi)|\\
&\le\Bigl(C\bigl(\tfrac78\bigr)-\tfrac32\bigl(\tfrac78\bigr)^2-\tfrac14+o(1)\Bigr)K^3\log b
\le\bigl(-0.0571+o(1)\bigr)K^3\log b .
\end{align*}
The right side tends to $-\infty$, which contradicts $|Y_K|\ge1$. \qed

\begin{remark}
The margin $\frac14+\frac32(\frac78)^2-C(\frac78)\ge0.05714$ per $K^3\log b$ is about $4\%$ of the cyclotomic cost. It
is too small for crude estimates: replacing the mean values of Lemma~\ref{lem:totient} by $\eu(d)\le d$ would lose
much more than the margin, so the arithmetic of the classes modulo~$3$ is needed. All error terms are uniform in $b$.
\end{remark}

\section{Remarks and numerical data}\label{sec:remarks}

\begin{remark}[Finite $K$]\label{rem:finite}
For $b=2$ we computed $\Delta_K(X)$ exactly over $\QQ$ and $\Delta_K(\xi)$ in interval arithmetic. The table gives the
true total $\log\bigl(c_K|\Delta_K(\xi)|\bigr)/(K^3\log2)$, where $c_K$ is the exact positive rational that makes
$c_K\Delta_K(X)$ a primitive integer polynomial; any certified normalisation is at least $c_K$, so this is the best
possible value at this $K$.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$K=10$: & $M=10$ & $M=8$ & $M=7$ & & \\
 & $+0.118$ & $-0.069$ & $-0.082$ & & \\
\midrule
$K=14$: & $M=14$ & $M=12$ & $M=11$ & $M=10$ & $M=8$\\
 & $+0.041$ & $-0.087$ & $-0.100$ & $-0.090$ & $-0.006$\\
\bottomrule
\end{tabular}
\end{center}
With $M=K$ the total is $+0.118$, $+0.072$, $+0.041$, $+0.029$, $+0.018$, $+0.009$, $+0.004$ for
$K=10,12,14,16,18,19,20$. It decreases slowly, as expected from the limit $C(1)-\frac74=-0.0044$ and the large
finite-size terms. With $M\approx\frac78K$ the total is already clearly negative at $K=10$. For the proved bounds
alone, the total $\bigl(\sum_d\eu(d)\Eb(d)-2\sum_{j<K}a_j-\frac32M(M+1)(K-1)\bigr)/K^3$ with
$M=\lfloor7K/8\rfloor$ is $+0.013$, $+0.004$ at $K=10,12$, becomes negative from $K=14$ on and is $-0.044$ at $K=64$. [Numerical]
\end{remark}

\begin{remark}[Checks]
We verified exactly that the polynomial
\[
P_K(X)=\prod_d\Phi_d(b)^{\Eb(d)}\,\kappa^{-(K-1)}\,\Delta_K(X)
\]
of Section~\ref{sec:proof} has integer coefficients in $165$ cases ($b\in\{2,3,6\}$, $3\le K\le11$, and eight values of $M$, among them
$M=\lfloor7K/8\rfloor$ and $M=K$), in $213$ further cases ($b\in\{2,4,6,10,12,18\}$, all $1\le M\le K$), and in $204$ cases with
$b\in\{9,14,15,20,21,35\}$, $3\le K\le14$; in the last group the cyclotomic factor is necessary in every case. The
content bound of Proposition~\ref{prop:badic} was checked in $338$ cases (it is attained in $68$), and the identity
$X-S_{3a}=Y+r_a\Gamma(r_a)$ modulo $6^{400}$. [Numerical]
\end{remark}

\begin{remark}[Fewer poles than rows]\label{rem:fewer}
The determinant has size $K$ and $M\le K$ poles. The three estimates depend on $M$ in different ways.
\begin{itemize}
\item The decay comes from the double zeros of the basis $B_i$ at the nodes $q^n$, $3\nmid n$. The poles $r_a=b^{3a}$
only enter through the bounded weight $1/D_M$ on the disc $|s|\le q$, so the decay is $-\frac14$ for every $M$.
\item The content is one factor $\kappa=b^{3M(M+1)/2}$ per row but one, so it is $\frac32\lambda^2$.
\item The cyclotomic cost has a part from the tails and clusters, which only sees the $M$ poles and is proportional to
$M^3$, and a rank part $3\beta(2K-M)^3$ from the simple poles of the moments $\nu_m$, $m\le2K-2-M$.
\end{itemize}
Lowering $M$ trades a gain of order $\lambda^2$ against costs of order $\lambda^3$ and $(2-\lambda)^3$. Since
$C(1)$ is only just below $\frac74$, the derivative decides, and the optimum is at $\lambda\approx0.8757$. The
nonvanishing argument (Section~\ref{sec:nonvan}) even becomes simpler when $K-M\to\infty$.
\end{remark}

\begin{remark}[The series of \cite{KriB}]\label{rem:lucasb}
The same device applies to the determinant of \cite{KriB} for $\sum_nb^{3n}/(b^{2n}-1)^3$. There the margin with $M=K$
poles is $0.00498$, and \cite[Remark~8.3]{KriB} predicts, heuristically, about $0.011$ in the limit with
$M\approx0.95K$. Measured with primitive parts at $b=2$, the true total changes from $-0.022$ ($M=12$) to
$-0.050$ ($M=10$) at $K=12$, and from $-0.027$ ($M=16$) to $-0.046$ ($M=14$) at $K=16$. So the measured margin roughly
doubles there as well. [Numerical] We have not redone the proof of \cite{KriB} with $M<K$.
\end{remark}

\begin{remark}[Other characters and other points]
(1) The construction works for any odd real character $\psi$ of conductor $f$ in weight $2$: replace the shift by $3$
by a shift by $f$, i.e.\ $w=q^f$. The symmetry $g(1/y)=g(y)$ again gives the full content, and the period sums
$\sum_{n\bmod d}\psi(n)g(\zeta^n)$ vanish for $f\mid d$, since $\psi$ is odd; so Proposition~\ref{prop:badic} and
Lemma~\ref{lem:period} carry over. For $\psi=\chi_{-4}$ this is the setting of \cite{UPLC}. The cyclotomic cost
depends on $f$ through the moments and the classes of $d$ modulo $f$, and we have not computed it for other
conductors. [Heuristic]

(2) At the integer points $t\ge3$ of Conjecture~\ref{conj:family} (e.g.\ $Z_{\chi_{-3},2}(3)=\sum_n\chi_{-3}(n)/
F_{2n}^2$) the parameter is the inverse square of a quadratic unit, and the role of the primes dividing $b$ is taken
by the Galois conjugate, as in \cite{KriL}. We have not carried this out.

(3) For $t=x+x^{-1}$ with rational non-integral $x=a/c$, the coefficients acquire denominators $c^n$ with $n$ of order
$K^3$, as in \cite[Remark~8.4]{KriB}. The margin cannot absorb them.
\end{remark}

\subsection*{Supplementary material}
The scripts used for the constant and for the numerical remarks are included with the source files:
\texttt{constant\_\allowbreak cert.py} (the certified bound of Proposition~\ref{prop:size}(i)),
\texttt{constant.py} and \texttt{constant\_\allowbreak rig.py} (the closed form and a second certified bound),
\texttt{exps.py}, \texttt{verify.py}, \texttt{bounds.py} (exact determinants, exponents and the integrality check),
\texttt{variant.py} and \texttt{lucasb\_\allowbreak variant.py} (the totals of Remarks~\ref{rem:finite}
and~\ref{rem:lucasb}). They use python-flint for exact rational and interval arithmetic.

\subsection*{Acknowledgements}
The proof, the computations and the text were produced with the help of Claude (Anthropic), an AI system. Two
independent AI referee passes checked the argument, recomputed the constant and searched the literature. Any errors
are the author's responsibility.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} has been formalised in Lean~4 with Mathlib. The formal statement is
\begin{center}
\texttt{theorem QChi3.irrational\_xi {\char123}b :~}$\mathbb N$\texttt{{\char125} (hb :~2~}$\le$\texttt{~b) :~Irrational (xi b)},
\end{center}
where $\texttt{xi}\ b=\sum_{n\ge0}(n+1)\,b^{n+1}/(b^{2(n+1)}+b^{n+1}+1)$ is a sum in $\RR$. The theorem depends
only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The code is available at
\url{https://github.com/telaviv/q-chi3-irrationality} (commit \texttt{e271c56}).

The formalisation is built on the Lean code of \cite{UPLC} for $\beta_{1/p}(2)$ (Apache License 2.0, commit
\texttt{92b487d}). Its directories \texttt{QZeta3} and \texttt{QCatalan} are used unmodified, including the final
irrationality criterion \texttt{QZeta3.irrational\_of\_poly\_approx}. The new part has about $8300$ lines. Lean and
Mathlib are at version \texttt{v4.35.0}. An independent check of the formal statement and definitions against this
text found no discrepancy.

\begin{center}
\small
\begin{tabular}{ll}
\toprule
Here & Lean\\
\midrule
Middle form in \eqref{eq:forms} & \texttt{QChi3.Decay.hasSum\_poleKernel}\\
Lemma~\ref{lem:moments} & \texttt{QChi3.Decay.hasSum\_monomial},\\
 & \texttt{QChi3.Decay.hasSum\_simplePole}\\
$\Delta_K(\xi)=\det[L(s^{i+j}/D_M)]$ & \texttt{QChi3.Decay.gram\_det\_eq}\\
Lemma~\ref{lem:aj} & \texttt{QChi3.aj\_lower}, \texttt{QChi3.bK\_lower}\\
Proposition~\ref{prop:decay} & \texttt{QChi3.Decay.decayBound}\\
Proposition~\ref{prop:nonvan} & \texttt{QChi3.NonVan.nonvanishing}\\
Proposition~\ref{prop:badic} & \texttt{QChi3.BAdic.badicContent}\\
Proposition~\ref{prop:local} & \texttt{QChi3.Denom.caseA\_local},\\
 & \texttt{QChi3.Denom.caseB\_local}\\
Corollary~\ref{cor:global} & \texttt{QChi3.Denom.integrality}\\
Proposition~\ref{prop:size}(ii) & \texttt{QChi3.Cost.cost} (constant $1.38$)\\
Section~\ref{sec:proof} & \texttt{QChi3.irrational\_xi\_of}\\
Theorem~\ref{thm:main} & \texttt{QChi3.irrational\_xi},\\
 & \texttt{QChi3.irrational\_lambert}\\
\bottomrule
\end{tabular}
\end{center}

The formal proof differs from the text in the following points. None of them changes a statement used in the
proof.
\begin{itemize}
\item The size of the denominator is proved with cubic constant $1.38$, in place of $C(7/8)=1.3412884\ldots$. Any
constant below $\frac14+\frac32(\frac78)^2=1.3984375$ closes the argument; the formal margin is $\frac{59}{3200}$
per $K^3\log b$, against $0.0571$ in the text. The weights are bounded above by chords on finitely many intervals
of $d/M$, the range $d\le M/20$ is bounded trivially, and the bound
$|\log\Phi_d(b)-\varphi(d)\log b|\le2$ is used in place of $1.25$.
\item The decay is proved with the prefactor $36^{K^2}$, by bounding the sum over permutations instead of using
Hadamard's inequality, uniformly in $M\le K$.
\item The $b$-adic content is proved without $p$-adic limits. The tails are truncated, and the variable is shifted
by the $p$-integral number $S_N$ for a large $N$.
\item The degree bound $\deg\Delta_K\le K$ is used in place of $\deg\Delta_K\le M$.
\item The local bounds are proved for a formal parameter $\tau$ and then specialised to $\tau=1/b$. The descent from
local bounds to a global denominator is adapted from \texttt{QCatalan}.
\end{itemize}
The following are not formalised:
\begin{itemize}
\item the divisor-series form in \eqref{eq:forms};
\item the limit $q\to1$;
\item the identity behind Corollary~\ref{cor:family}, so only the irrationality of $(B-B^{-1})^2\xi(B^2)$ follows
formally;
\item Proposition~\ref{prop:size}(i) and the closed form of $C(\lambda)$;
\item Conjecture~\ref{conj:family};
\item the numerical remarks of Section~\ref{sec:remarks}.
\end{itemize}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}